\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[a4paper,hmargin=23mm,vmargin=25mm]{geometry}
\usepackage{lmodern,microtype,xcolor}
\usepackage{tikz,needspace}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{pdftitle={Sharp fractional Helly bounds for common affine flats},pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Kcal}{\mathcal K}

\title{Sharp fractional Helly bounds for common affine flats\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'{a}clav Rozho\v{n} \qquad Robert \v{S}\'{a}mal\\[0.4em]
Martin \v{S}indel\'{a}\v{r} \qquad Adri\'{a}n Z\'{a}me\v{c}n\'{i}k}
\date{}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\Needspace{38\baselineskip}\BolzanoBibliography{#1}\small\raggedright}
\begin{document}
\maketitle
\begin{abstract}
If an $\alpha$ fraction of the $(d-k+1)$-tuples of closed convex
sets in $\R^d$ have an intersection containing a whole affine
$k$-flat, then a fraction $1-(1-\alpha)^{1/(d-k+1)}$ of the sets
share such a flat. This coefficient is best possible, resolving the
sharp fractional De Santis question of Ludwigson and Sober\'on.
The geometric result behind the bound is $(d-k)$-collapsibility of
the common-flat complex, proved by coordinating convex sweeps in
varying quotient spaces.
\end{abstract}

\section{Introduction}
\subsection{Background and the source problem}
Helly's theorem says that a finite family of convex sets in the plane
has a common point whenever every three or fewer members do; in $\R^d$, the
corresponding number is $d+1$~\cite{Helly}. The fractional question is
what remains true if only a proportion $\alpha$ of those small
subfamilies intersect. The fractional Helly theorem guarantees a point
belonging to a positive fraction of all the sets~\cite{KL}. Its sharp
form gives the fraction $1-(1-\alpha)^{1/(d+1)}$~\cite{Kalai,Eckhoff}.
Thus local intersection data forces a large subfamily with a common
point. As the proportion of intersecting tuples tends to one, the
guaranteed fraction of sets sharing a point also tends to one.

Here the object to be shared is a whole affine flat. An affine
$k$-flat is a translate of a $k$-dimensional linear subspace: a point
when $k=0$, a line when $k=1$, and a plane when $k=2$. We ask for such
a flat to be \emph{contained in every set of a subfamily}. This is
stronger than asking the intersection to have dimension at least $k$:
a disk has dimension two but contains no whole line. It also differs
from finding a flat that merely meets each set, the transversal
problem discussed, for example, in~\cite[Section~6]{Soberon}.

Parallel strips in the plane give the simplest picture. Their
intersection contains a line exactly when their projected intervals
on the common normal line intersect. This reduces the question to
one dimension. Two strips with different directions, however, can
have a two-dimensional bounded intersection and still share no
line; see Figure~\ref{fig:strips}. In a general family the directions
may vary, so there need not be a single projection that works for
all subfamilies.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}
\fill[blue!12] (-2.3,-.55) rectangle (2.3,.45);
\fill[orange!18] (-2.3,-.05) rectangle (2.3,.95);
\draw[blue!65!black] (-2.3,-.55)--(2.3,-.55) (-2.3,.45)--(2.3,.45);
\draw[orange!80!black] (-2.3,-.05)--(2.3,-.05) (-2.3,.95)--(2.3,.95);
\draw[<->,very thick,red!65!black] (-2.45,.2)--(2.45,.2);
\node at (0,1.3) {Parallel strips};
\node at (0,-1.0) {A whole common line};
\end{scope}
\begin{scope}[xshift=6.2cm]
\fill[blue!12] (-2.3,-.55) rectangle (2.3,.45);
\fill[orange!18] (-.5,-.85) rectangle (.5,1.05);
\fill[red!18] (-.5,-.55) rectangle (.5,.45);
\draw[blue!65!black] (-2.3,-.55)--(2.3,-.55) (-2.3,.45)--(2.3,.45);
\draw[orange!80!black] (-.5,-.85)--(-.5,1.05) (.5,-.85)--(.5,1.05);
\node at (0,1.3) {Different directions};
\node at (0,-1.2) {A bounded common rectangle};
\end{scope}
\end{tikzpicture}
\caption{Two strip configurations, shown inside a drawing window. A two-dimensional intersection need not contain a line: the common translation directions determine whether it does.}
\label{fig:strips}
\end{figure}

Nevertheless, the correct dimension is the codimension
$q=d-k$. De Santis~\cite{DS}, restated in~\cite[Theorem~1]{LS}, proved
that if every $q+1$ or fewer members of a finite family of
\emph{closed} convex sets contain a common $k$-flat, then the entire
family does. Ludwigson and Sober\'on~\cite[Theorem~5]{LS} established
a fractional version: if an $\alpha$ fraction of the $(q+1)$-tuples
have this property, at least an $\alpha/(q+1)$ fraction of the sets
share a $k$-flat. Their Section~6 asks for the optimal coefficient.

\begin{question}[{\cite[Section~6]{LS}}]\label{q:source}
For closed convex sets in $\R^d$, does the fractional De Santis
theorem hold with the sharp ordinary fractional Helly coefficient
in dimension $q=d-k$, namely
\begin{equation}\label{eq:beta}
 \beta=1-(1-\alpha)^{1/(q+1)}?
\end{equation}
\end{question}

The difference is substantial when most tuples are good. For common
lines in the plane, $q=1$: if $99\%$ of the pairs contain a common
line, the proposed coefficient guarantees one line contained in at
least $90\%$ of all sets. The earlier coefficient guarantees only
$49.5\%$. More generally, the proposed bound tends to one as
$\alpha\to1$, as the non-fractional De Santis theorem suggests.

\subsection{Contribution}
The sharp coefficient is valid. In fact, the intersection patterns
have a stronger combinatorial property that explains the dimension
reduction and gives an exact finite counting bound.
\begin{enumerate}
\item Theorem~\ref{thm:fractional-main} answers
Question~\ref{q:source}. Theorem~\ref{thm:finite} gives its exact
finite form, and Theorem~\ref{thm:construction} supplies matching
examples with distinct closed convex sets.
\item Theorem~\ref{thm:collapsible} proves that the complex of
common-$k$-flat subfamilies is $q$-collapsible. This answers the
closed-convex version of the second question in~\cite[Section~6]{LS}.
\end{enumerate}

\begin{theorem}[Sharp fractional Helly theorem for common flats]
\label{thm:fractional-main}
Let $0\le k<d$ be integers, put $q=d-k$, and fix $0<\alpha\le1$.
Let $C_1,\ldots,C_n$ be closed convex sets in $\R^d$, where $n\ge q+1$.
If at least $\alpha\binom n{q+1}$ of their $(q+1)$-element subfamilies have an
intersection containing an affine $k$-flat, then some affine
$k$-flat is contained in at least
\[
 \bigl(1-(1-\alpha)^{1/(q+1)}\bigr)n
\]
of the sets. For each $0<\alpha\le1$, the coefficient is best
possible uniformly in $n$, even when the sets must be distinct.
\end{theorem}

A subfamily with a common flat will be called a \emph{face}. Its
subfamilies are again faces, so these faces form a simplicial
complex. To be $q$-collapsible means that this complex can be
removed in stages, each stage starting from a face of size at most
$q$ that belongs to only one maximal remaining face. At that stage
one removes the starting face and all faces containing it. The
formal convention, including the final empty face, is given in
Section~\ref{sec:collapse}.

\begin{question}[Closed-convex form of {\cite[Section~6]{LS}}]
\label{q:collapse-source}
Is the common-$k$-flat complex of every finite family of closed
convex sets in $\R^d$ $(d-k)$-collapsible?
\end{question}

Theorem~\ref{thm:collapsible} proves precisely this statement.
Theorem~5 of~\cite{LS} assumes closedness; its concluding
collapsibility question says only ``convex sets.'' We retain the
closedness assumption throughout. Its role is geometric: a whole
line in a closed convex set forces translation invariance in that
direction, whereas this fails for nonclosed convex sets
(Section~\ref{sec:translation}). The unrestricted nonclosed version
is therefore not asserted here. When $k=d$, the only possible flat
is $\R^d$ itself, and the fractional statement reduces to counting
members equal to $\R^d$.

\subsection{Why the dimension drops}
The proof starts with the preceding translation observation. Each
set $C$ has a linear space $L(C)$ of directions along which every
translate of every point stays in $C$. If an intersection is
nonempty, it contains a $k$-flat exactly when the participating sets
have at least $k$ linearly independent common translation directions
(Lemma~\ref{lem:lineality}). Equivalently, their normal spaces
$L(C)^{\perp}$ together span at most $q$ dimensions. The relevant
quotient space is therefore small, but it depends on the subfamily.

Ludwigson and Sober\'on already use a small geometric certificate:
for a nonempty intersection they select a contained flat of largest
dimension, and among those the one closest to the origin. Their
Lemma~2 shows that, if the selected flat has dimension $\ell$,
at most $d-\ell$ members determine it~\cite{LS}. Assigning each good tuple to such
a small subfamily gives their fractional bound by counting preimages.
The sharp coefficient will follow from controlling the whole complex
through a compatible sequence of removals starting from small faces.

For families of convex sets in $\R^q$, Wegner's proof of
collapsibility~\cite{Wegner,Tancer} sweeps a linear functional across
the sets. A generic extremal point is determined by at most $q$
constraints, and those constraints identify a face that can be
removed. For common flats, performing unrelated sweeps in the
different quotient spaces would not by itself give a valid global
order of removals.

We first replace the given family by polyhedral cylinders with
compact bases, preserving exactly which subfamilies contain a
common flat. Their feasible intersections become compact polytopes
in their respective normal spaces. A generic linear functional
then chooses an extremal vertex for each face. Faces with the same
normal space and extremal vertex form a single interval, whose
smallest face has at most $q$ members. The ordering is the crucial
step: process larger normal spaces first, and then vertices in
increasing functional value within each space. This makes every
interval a valid collapse. Lemma~\ref{lem:cylinder-reduction}
justifies the reduction and perturbations even when the original
sets are unbounded or have empty interior.

\subsection{Relation to the Helly literature}
The general context is surveyed in~\cite{ADS,BK}; Tancer~\cite{Tancer}
explains how convex intersection patterns are studied through
simplicial complexes. For $k=0$, the common-flat complex is just the
ordinary nerve, and our collapsibility statement is Wegner's
theorem~\cite{Wegner}. The new geometric step is the compatibility
of the quotient-space sweeps when $k>0$.

The counting step is established topology. A $q$-collapsible complex
is $q$-Leray: every induced subcomplex has zero reduced homology in
degrees at least $q$. Kalai's upper-bound theorem, in the integral
formulation of Alon, Kalai, Matou\v sek and
Meshulam~\cite[Section~6, Theorems~12 and~13]{AKMM}, then gives the
exact finite inequality and the coefficient~\eqref{eq:beta}.
Accordingly, the coefficient itself is classical; the contribution
is to place the common-flat complex in the class to which that
coefficient applies. The equality construction is the classical
hyperplane pattern, realized here by distinct sets and lifted by
taking products with $\R^k$.

Kalai and Meshulam's topological colorful Helly theorem~\cite{KM05}
and their work on Leray numbers under projections~\cite{KM08}
provide related ways to derive Helly consequences from intersection
topology. More recent optimal colorful fractional theorems for
collapsible complexes~\cite[Theorems~1.4 and~1.5]{CCKK} and Leray
complexes~\cite[Theorem~1.9]{McGinnis} also apply once the geometric
property is established. Ludwigson and Sober\'on already give a
selection-structure theorem for common flats~\cite[Theorem~6]{LS},
extending the framework of~\cite[Theorem~6]{Soberon}. Results prescribing only
the dimension of an intersection, such as~\cite[Theorem~1.5]{Rao},
concern a different geometric condition, as the strip example shows.

\section{Translation invariance}\label{sec:translation}
For a nonempty closed convex set $C$, define its lineality space by
\[
L(C)=\{v\in\R^d:x+tv\in C\text{ for all }x\in C,\ t\in\R\}.
\]
The space $L(C)$ is linear. Scalar closure follows from the definition, and if $v,w\in L(C)$ then translating first by $tv$ and then by $tw$ shows $v+w\in L(C)$.

The translation statement in the next lemma is a special case of
the cone-translation observation in~\cite[Lemma~4.1]{Barany}.

\begin{lemma}\label{lem:lineality}
If a nonempty closed convex set $C$ contains $a+\R v$, then $v\in L(C)$. Consequently, for nonempty closed convex sets $C_i$, $i\in I$, their intersection contains a $k$-flat if and only if
\begin{equation}\label{eq:rank}
\bigcap_{i\in I}C_i\ne\varnothing
\quad\text{and}\quad
\dim\left(\sum_{i\in I}L(C_i)^\perp\right)\le d-k.
\end{equation}
\end{lemma}
\begin{proof}
Fix $x\in C$ and $t\in\R$. For each positive integer $N$, convexity gives
\[
\left(1-\frac1N\right)x+\frac1N(a+Ntv)
=x+tv+\frac{a-x}{N}\in C.
\]
Closedness then gives $x+tv\in C$ on letting $N\to\infty$. This proves the first assertion.

If a common flat is $x+V$, where $\dim V=k$, its lines show $V\subseteq L(C_i)$ for every $i$. Conversely, if $x$ lies in the intersection and $\bigcap_iL(C_i)$ has dimension at least $k$, any $k$-dimensional subspace $V$ of that intersection gives $x+V\subseteq C_i$ for all $i$. Finally,
\[
\left(\sum_{i\in I}L(C_i)^\perp\right)^\perp=\bigcap_{i\in I}L(C_i),
\]
which proves~\eqref{eq:rank}. The empty family also satisfies the equivalence, with the empty sum interpreted as the zero subspace.
\end{proof}

For a concrete instance of \eqref{eq:rank}, take the three coordinate
slabs $C_i=\{x\in\R^3:|x_i|\le1\}$, $i=1,2,3$, and ask for common
lines. Here $L(C_i)^\perp$ is spanned by the $i$th coordinate vector.
Every pair has a common line in the remaining coordinate direction,
but the triple intersection is a bounded cube. All ordinary intersections
are nonempty; it is the growth of the sum of normal spaces from dimension
two to dimension three that destroys the common line. This is exactly
the additional information that the common-flat complex must record.

\begin{remark}
Closedness in Lemma~\ref{lem:lineality} cannot simply be omitted. The convex set
\[
C=\{(x,y)\in\R^2:y>0\}\cup\{(0,0)\}
\]
contains the horizontal line at height one, but horizontal translation does not preserve its boundary point $(0,0)$. Convexity follows because every nontrivial convex combination involving a point with positive second coordinate still has positive second coordinate. This example explains the use of the closedness assumption in~\cite[Theorem 5]{LS}.
\end{remark}

\section{Polyhedral cylinders and collapsibility}\label{sec:collapse}

Fix integers $0\le k\le d$ and put $q=d-k$. Families are indexed by
$[n]=\{1,\ldots,n\}$; repetitions and empty members are allowed.
Their common-$k$-flat complex is
\begin{equation}\label{def:complex}
 \Kcal=\left\{I\subseteq[n]:\bigcap_{i\in I}C_i
       \text{ contains an affine }k\text{-flat}\right\}.
\end{equation}
The empty intersection is $\R^d$, so the empty face belongs to
$\Kcal$. A label whose set contains no $k$-flat is not a vertex.

An elementary $q$-collapse removes an interval
$[B,T]=\{I:B\subseteq I\subseteq T\}$, where $B$ is contained in the
unique maximal face $T$ of the current complex and $|B|\le q$.
A complex is $q$-collapsible if such removals reduce it to the void
complex. The empty face is allowed as $B$; in particular, a simplex
is $0$-collapsible. This is the convention in~\cite[Section 2]{Tancer}.
For $k=0$ the theorem below is Wegner's convex-nerve theorem; the
proof coordinates the usual polyhedral sweep across different
normal spaces when $k>0$.

\begin{lemma}[Reduction to bounded-base polyhedral cylinders]
\label{lem:cylinder-reduction}
The common-$k$-flat complex of a finite family of closed convex sets
can also be realized by sets $D_i=P_i+L_i$, where $P_i$ is a compact
polytope and $L_i$ is a linear subspace. Labels which are not vertices can be omitted.
Furthermore, the $D_i$ can be chosen full-dimensional, with every
nonempty intersection having interior, and with finite inequality
descriptions
\begin{equation}\label{eq:cylinder-inequalities}
 D_i=\{x:a_h\cdot x\le b_h\quad(h\in H_i)\}
\end{equation}
in which no linearly dependent collection of the labelled normals
$a_h$ has a common point on all its bounding hyperplanes. The labels
in different $H_i$ are distinct, even if the original sets were equal.
The normals of $D_i$ span $L_i^\perp$.
\end{lemma}
\begin{proof}
Discard labels which are not vertices of the common-flat complex.
For each nonempty face $I$, choose a contained flat $x_I+V_I$ with
$\dim V_I=k$. For each remaining label put
\[
 P_i^0=\operatorname{conv}\{x_I:i\in I\},\qquad
 L_i=\sum_{I\ni i}V_I,\qquad D_i^0=P_i^0+L_i.
\]
Lemma~\ref{lem:lineality} gives $L_i\subseteq L(C_i)$, so
$D_i^0\subseteq C_i$. Every chosen witness flat is retained.
Consequently these cylinders have exactly the original common-flat
complex. The sum of a compact polytope and a subspace is closed:
it is the inverse image of a compact polytope under projection onto
$L_i^\perp$. Its lineality is exactly $L_i$.

We justify small perturbations without an assumption of boundedness
in the ambient space. Put $A_i=L_i^\perp$. For a subfamily $I$ write
$W_I=\sum_{i\in I}A_i$. The linear map
\[
 W_I\longrightarrow\bigoplus_{i\in I}A_i,
 \qquad x\longmapsto(\pi_{A_i}x)_{i\in I}
\]
is injective: a vector in its kernel lies both in $W_I$ and in
$\bigcap_{i\in I}L_i=W_I^\perp$. In finite dimensions its inverse
on its image is bounded. Thus bounded projections onto all $A_i$
bound the norm of a vector in $W_I$.

The ordinary nerve records subfamilies with nonempty intersection.
Replace $D_i^0$ by $D_i^0+\varepsilon[-1,1]^d$. For all sufficiently
small common $\varepsilon>0$, this preserves that nerve.
Indeed, if an originally empty intersection became nonempty for
$\varepsilon_j\downarrow0$, project witnesses onto $W_I$.
Their projections onto each $A_i$ remain bounded, because
$\pi_{A_i}D_i^0$ is compact. The preceding injectivity makes the
witnesses bounded. A convergent subsequence would give a point
of the originally empty intersection. There are only finitely many
subfamilies. Existing intersections remain nonempty and now contain
an open ball, since any old common point has an $\varepsilon$-ball
in every thickened member. Lineality spaces stay equal to $L_i$.
The lineality criterion therefore preserves the common-flat complex.

Each thickened member has a full-dimensional compact polytope as
its quotient by $L_i$, so it has a finite description
\eqref{eq:cylinder-inequalities}, with nonzero normals in $A_i$.
Those normals span $A_i$, and their common recession cone is $L_i$.
There is an open neighborhood of the right-hand-side vector in
which the entire ordinary nerve is constant. Feasible intersections
retain a point satisfying all inequalities strictly. Infeasible
intersections cannot become feasible along a sequence converging
to the original right-hand side: the quotient of each member is
uniformly bounded in such a sequence. To verify this last assertion,
an unbounded sequence in $A_i$ with bounded right-hand sides would,
after normalization and passage to a subsequence, give a nonzero
recession vector in $A_i$, contradicting boundedness of the quotient.
The injective projection map above then bounds joint witnesses in
$W_I$, and a limit gives the claimed contradiction.

Finally choose the right-hand sides generically inside this open
neighborhood. For each linearly dependent collection $J$ of normals,
choose a nonzero vector $(c_h)_{h\in J}$ with $\sum_{h\in J}c_ha_h=0$ and
avoid the proper hyperplane $\sum_{h\in J}c_hb_h=0$ in parameter
space. Finitely many proper hyperplanes cannot cover an open set.
The resulting bounding hyperplanes of a dependent collection have
no common point. Recession and lineality depend only on the normals,
so they are unchanged. The nerve and common-flat complex are
unchanged as well.
\end{proof}

\begin{theorem}[Collapsibility of the common-flat complex]
\label{thm:collapsible}
For $0\le k\le d$, the common-$k$-flat complex of a finite family of
closed convex sets in $\mathbb R^d$ is $(d-k)$-collapsible.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:cylinder-reduction} and its labelled inequalities.
For each nonempty feasible subfamily $I$, put
\[
 W_I=\sum_{i\in I}A_i,\qquad
 P_I=W_I\cap\bigcap_{i\in I}D_i.
\]
Then $P_I$ is a full-dimensional compact polytope in $W_I$.
Boundedness follows from the injective projection argument in the
lemma, and full dimension follows by projecting an interior point
of the intersection onto $W_I$. Moreover
$\bigcap_{i\in I}D_i=P_I+W_I^\perp$.
The common-flat faces are precisely the feasible $I$ with
$\dim W_I\le q=d-k$. Include $I=\varnothing$ with $W_I=0$ and $P_I=\{0\}$.

At a vertex of $P_I$, the active labelled normals are linearly
independent by general position. They span $W_I$, since otherwise
a nonzero direction in $W_I$ perpendicular to all active normals
could be followed a short distance in both directions while
preserving every inequality, contrary to extremality. Thus exactly
$r=\dim W_I$ labelled inequalities are active at each vertex.

Choose a vector $u\in\mathbb R^d$ with two generic properties.
First, for each fixed space $W$, require $u\cdot v\ne u\cdot w$
for any distinct vertices $v,w$ among all polytopes $P_I$ with
$W_I=W$. Second, for every
independent collection of active normals spanning a space $W$,
$\pi_Wu$ does not belong to the span of any proper subcollection.
Each forbidden condition is a proper linear subspace or hyperplane;
there are finitely many, so such $u$ exists.
Let $v_I$ be the unique vertex maximizing $u\cdot x$ on $P_I$.

Fix a possible pair $(W,v)=(W_I,v_I)$, with $r=\dim W$.
Let $J$ be the $r$ active inequalities of $I$ at $v$, and let $B$
be the set of their owner labels. Then $|B|\le r\le q$ and
$\sum_{i\in B}A_i=W$. Write
$\pi_Wu=\sum_{h\in J}\lambda_ha_h$.
Every coefficient is positive. For if $w_h\in W$ is dual to the
active normals, so that $a_j\cdot w_h=\mathbf1_{j=h}$, then
$v-tw_h$ is feasible for small positive $t$. Optimality forces
$\lambda_h\ge0$, and the second generic property rules out zero.

No additional labelled inequality with its normal in $W$ can be
active at $v$: together with $J$ it would be a dependent collection
of hyperplanes through the same point. Define
\[
 T=\{i:A_i\subseteq W\text{ and }v\in D_i\}.
\]
The faces with pair $(W,v)$ are exactly the interval $[B,T]$.
To prove one inclusion, if $B\subseteq S\subseteq T$, the active
normals force $W_S=W$ and $v\in P_S$. For every $x\in P_S$,
\[
 u\cdot(x-v)=\sum_{h\in J}\lambda_h(a_h\cdot x-b_h)\le0.
\]
Equality forces all $r$ active equations, and hence $x=v$.
Thus $v_S=v$. Conversely, a face $S$ with the same pair is
contained in $T$. Its optimum must use all $r$ active inequalities
in $J$: these are the only possible active inequalities with
normals in $W$. If one were absent, the corresponding dual
direction would give a feasible local increase of the objective,
since the missing coefficient $\lambda_h$ is positive. Therefore
$B\subseteq S$. The interval description also shows that $B,T$
do not depend on the initial choice of $I$ with this pair.

Order these pairs first by decreasing $\dim W$, then by any fixed
order among spaces of the same dimension, and finally, for a fixed
$W$, by increasing $u\cdot v$. Remove their intervals in this order.
At the moment $[B,T]$ is removed, any remaining face $S$ containing
$B$ has $W\subseteq W_S$. A larger dimension has already been
removed, so $W_S=W$. The intersection for $S$ is contained in
that for $B$, giving $u\cdot v_S\le u\cdot v$. A strict inequality
has also already been processed. Equality identifies the same
vertex, by the first generic property; hence $S\subseteq T$.
Thus $T$ is the unique maximal remaining face containing $B$.
Each interval removal is an elementary $q$-collapse.
The intervals partition all faces, so the procedure reaches the
void complex. The last, zero-dimensional interval consists of the
simplex on whole-space members and uses $B=\varnothing$.
\end{proof}

For a complex $X$ on a specified ground set, write
$X[S]=\{I\in X:I\subseteq S\}$ for its induced subcomplex.
It is $q$-Leray if $\widetilde H_j(X[S];\Z)=0$ for all
$j\ge q$ and all $S$. Only nonnegative homological degrees enter
this definition. The following standard implication is included
with integral coefficients, as required by the formulation
of the upper-bound theorem in~\cite[Section~6]{AKMM}.

\begin{lemma}[The homological consequence]\label{lem:collapse-leray}
A $q$-collapsible complex is $q$-Leray over $\mathbb Z$.
\end{lemma}
\begin{proof}
Restrict a collapse $[B,T]$ to a ground-set subset $S$. If
$B\nsubseteq S$, nothing is removed. Otherwise the restricted
removal is $[B,T\cap S]$, again with a unique maximal face and
$|B|\le q$. Thus every induced subcomplex is $q$-collapsible.

For one collapse $X\to X'$, the relative augmented chain complex
is generated by faces $B\cup J$, $J\subseteq T\setminus B$.
If $T\setminus B\ne\varnothing$, this is a shifted augmented
chain complex of a nonempty simplex and is acyclic; a contraction
is obtained by adjoining a fixed vertex of $T\setminus B$ to
faces not already containing it, with the simplicial boundary sign.
If $T=B$, its only generator has degree $|B|-1<q$.
In either case relative homology vanishes in all degrees at least
$q$. The long exact sequence of the pair~\cite[Section~2.1]{Hatcher} makes homology in those
degrees invariant through each collapse. At the void complex it
is zero. Apply this observation to every induced subcomplex.
\end{proof}

\begin{corollary}[Sharpness of the collapse parameter]
\label{cor:collapse-sharp}
For every $q\ge1$ and $k\ge0$, there are distinct closed convex
sets in $\mathbb R^{q+k}$ whose common-$k$-flat complex is not
$(q-1)$-collapsible.
\end{corollary}
\begin{proof}
Use $q+1$ of the Vandermonde hyperplanes from
Theorem~\ref{thm:construction}, and take their products with
$\mathbb R^k$. Exactly the proper subfamilies have a common
$k$-flat, so the complex is the boundary of a $q$-simplex.
Its reduced homology in degree $q-1$ is nonzero: the alternating
sum of its facets is a cycle, and there is no $q$-simplex whose
boundary could fill it. For $q=1$, this is the nonzero reduced
zero-cycle on two vertices. Lemma~\ref{lem:collapse-leray}
therefore rules out $(q-1)$-collapsibility.
\end{proof}

\section{The finite bound and fractional coefficient}
Write $g_{q+1}$ for the number of $(q+1)$-element subfamilies with a common $k$-flat, and $M$ for the largest cardinality of a subfamily with that property. We use $\binom ab=0$ when $0\le a<b$.

\begin{theorem}[Kalai's upper bound, {\cite[Theorem 13]{AKMM}}]\label{thm:kalai}
Let $q\ge1$. If a $q$-Leray complex $X$ has $n$ vertices and largest face size $M\ge q$, then
\begin{equation}\label{eq:kalai}
f_q(X)\le\binom n{q+1}-\binom{n-M+q}{q+1},
\end{equation}
where $f_q(X)$ counts faces of size $q+1$.
\end{theorem}

The formulation in~\cite[Theorem 13]{AKMM} says that exceeding $\binom n{q+1}-\binom{n-r}{q+1}$ forces a face of dimension $q+r$. Set $r=M-q$ to obtain~\eqref{eq:kalai}; such a face would have $M+1$ vertices. If $M=q$, the inequality simply says $f_q(X)=0$.

\begin{theorem}\label{thm:finite}
Fix $0\le k\le d$ and put $q=d-k$. Let $C_1,\ldots,C_n$ be
closed convex sets in $\R^d$, where $n\ge q+1$. If $q\ge1$ and $M\ge q$, then
\begin{equation}\label{eq:finite}
g_{q+1}\le\binom n{q+1}-\binom{n-M+q}{q+1}.
\end{equation}
If $q=0$, then $g_1=M$. In all cases, for $0<\alpha\le1$,
\begin{equation}\label{eq:fractional}
g_{q+1}\ge\alpha\binom n{q+1}\quad\Longrightarrow\quad
\frac Mn\ge1-(1-\alpha)^{1/(q+1)}.
\end{equation}
\end{theorem}
\begin{proof}
Suppose $q\ge1$. Theorem~\ref{thm:collapsible} and Lemma~\ref{lem:collapse-leray} make $\Kcal$ $q$-Leray. For any original index not already a vertex, add it as an isolated vertex. On every induced subcomplex, this changes no positive-degree homology. It therefore preserves $q$-Lerayness, the number of faces of size $q+1\ge2$, and the largest face size $M\ge1$. Now the complex has exactly $n$ vertices, and Theorem~\ref{thm:kalai} gives~\eqref{eq:finite}.

Under the hypothesis of~\eqref{eq:fractional}, at least one good tuple exists, so $M\ge q+1$. Combining that hypothesis with~\eqref{eq:finite} yields
\[
\frac{\binom{n-M+q}{q+1}}{\binom n{q+1}}\le1-\alpha.
\]
Every factor in the following product is nonnegative, and each numerator is at least $n-M$ while each denominator is at most $n$:
\[
\frac{\binom{n-M+q}{q+1}}{\binom n{q+1}}
=\prod_{j=0}^{q}\frac{n-M+q-j}{n-j}
\ge\left(\frac{n-M}{n}\right)^{q+1}.
\]
The denominators are positive because $n\ge q+1$. The identity remains valid at $M=n$, when the last numerator is zero. Taking the $(q+1)$st root proves~\eqref{eq:fractional}.

If $q=0$, then $k=d$, and the only affine $d$-flat is $\R^d$ itself. Precisely the members equal to $\R^d$ qualify, and all of them have a common $d$-flat. Thus $g_1=M$, and~\eqref{eq:fractional} reduces to $M\ge\alpha n$.
\end{proof}

\section{Equality and optimality}\label{sec:sharp}
\begin{theorem}\label{thm:construction}
Let $q\ge1$, $k\ge0$, $d=q+k$, $n\ge q+1$, and $q\le m\le n$. There are $n$ distinct closed convex sets in $\R^d$ with largest common-$k$-flat subfamily of size $m$ and
\begin{equation}\label{eq:equality}
g_{q+1}=\binom n{q+1}-\binom{n-m+q}{q+1}.
\end{equation}
\end{theorem}
\begin{proof}
Put $t=m-q$ and $N=n-m+q$, so $t\ge0$, $N\ge q$ and $t+N=n$. Choose distinct real numbers $a_1,\ldots,a_N$. In $\R^q$, define
\[
H_j=\left\{x:\sum_{\ell=1}^{q}a_j^{\ell-1}x_\ell=a_j^q\right\}.
\]
Every $q$ hyperplanes have a unique common point, since their coefficient matrix is Vandermonde and invertible. No $q+1$ have a common point: otherwise the monic polynomial
\[
z^q-\sum_{\ell=1}^{q}x_\ell z^{\ell-1}
\]
would have $q+1$ distinct roots. These hyperplanes are distinct. For $q=1$ they are the distinct points $a_j$; for $q\ge2$, the first coefficient is one and the second coefficient determines $a_j$, so their equations cannot be scalar multiples.

Choose $t$ concentric closed balls with distinct sufficiently large positive radii, all containing every intersection point of $q$ hyperplanes. These are distinct from one another and from the hyperplanes. A subfamily of these $N+t$ sets intersects if and only if it contains at most $q$ hyperplanes. More than $q$ is impossible by construction. For at most $q$, extend the selected hyperplanes to $q$ of them, possible since $N\ge q$; their common point lies in all the selected hyperplanes and all the balls.

The largest intersecting subfamily has all $t$ balls and $q$ hyperplanes, hence size $m$. Among subfamilies of size $q+1$, precisely those consisting entirely of hyperplanes fail to intersect; this gives~\eqref{eq:equality}. Replace each set $D$ by $D\times\R^k$. These products remain distinct, closed and convex. An intersection of products is nonempty exactly when the corresponding intersection in $\R^q$ is nonempty; in that event it contains a fiber $\{x\}\times\R^k$. Thus the counts and maximum size are preserved for common $k$-flats.
\end{proof}

\begin{corollary}\label{cor:optimal}
For $q=d-k\ge1$, the largest coefficient valid uniformly for all finite families in~\eqref{eq:fractional} is $1-(1-\alpha)^{1/(q+1)}$. The same is true if all members must be distinct.
\end{corollary}
\begin{proof}
Validity follows from Theorem~\ref{thm:finite}. For $\alpha=1$, coefficient one is valid and cannot be exceeded. Suppose $0<\alpha<1$ and put $b=1-(1-\alpha)^{1/(q+1)}$. For sufficiently large $n$, let
\[
t_n=\lceil bn\rceil,\quad N_n=n-t_n,\quad m_n=t_n+q.
\]
Since $b<1$, eventually $N_n\ge q$ and $m_n\le n$. Theorem~\ref{thm:construction} gives a distinct family with good-tuple density
\[
1-\frac{\binom{N_n}{q+1}}{\binom n{q+1}}
\ge1-\left(\frac{N_n}{n}\right)^{q+1}
\ge1-(1-b)^{q+1}=\alpha.
\]
For the first inequality, each factor $(N_n-j)/(n-j)$, $0\le j\le q$, is nonnegative and at most $N_n/n$; this follows from $N_n\le n$. The second uses $t_n\ge bn$. The largest qualifying subfamily nevertheless has relative size
\[
\frac{m_n}{n}=\frac{\lceil bn\rceil+q}{n}\longrightarrow b.
\]
Every proposed coefficient greater than $b$ therefore fails for sufficiently large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fractional-main}]
The implication~\eqref{eq:fractional} in Theorem~\ref{thm:finite}
gives the asserted common-flat subfamily. Corollary~\ref{cor:optimal}
proves that no larger coefficient works uniformly, including for
distinct families.
\end{proof}

\begin{example}[The case $q=1$]
Take three distinct points on the line and two distinct closed intervals containing all three points. Here $n=5$, $m=3$, and exactly the three pairs of points fail to intersect. Thus $g_2=\binom52-\binom32=7$, while no four members have a common point. Multiplying by $\R^k$ gives the same example for common $k$-flats in $\R^{k+1}$.
\end{example}

For $q=0$, the coefficient $\alpha$ is optimal when repetitions
are allowed, by taking $\lceil\alpha n\rceil$ copies of $\R^d$
and empty sets in the remaining positions. With distinct members,
at most one set equals $\R^d$, so that sharpness assertion does not
apply; this is why Theorem~\ref{thm:fractional-main} assumes $k<d$.

\end{document}